\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{
 pdftitle={Forgetting tests in monotone decision tree learning},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Proper learning under the uniform distribution},
 pdfkeywords={Decision trees, membership queries, monotone functions, Fourier expansion}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ee}{\mathbb E}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\calD}{\mathcal D}
\newcommand{\calG}{\mathcal G}
\newcommand{\calQ}{\mathcal Q}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Forgetting tests in decision trees]{Forgetting tests in\\monotone decision tree learning}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
We study when a search for a decision tree can replace the answers
on a path by a different restriction of the target. For a set $S$
of coordinates, let $q(S)$ be the least probability of reading all
of $S$ on a uniform input, minimized over exact trees. These minima
need not be simultaneous. Their sum is at most the number of leaves
of any exact tree. We use local computations of $q$ to learn from
membership queries when the functions remaining at the nodes can be
approximated by restrictions to unions of a few sets with large $q$.
An exact algorithm for increasing functions uses the subsets of
monomials of the real polynomial, with a separate bound for recovering
this family.

The distinction between retaining tests and representing their
effect can be large. For each fixed error below one half we give
increasing targets with $s$-leaf trees for which, on a constant
fraction of uniform inputs, covering the tests of any accurate tree
takes $\Omega((\log s)^{1/(14\log_2 6)})$ sets of positive $q$. Yet one such set per remaining function suffices for
polynomial-time exact learning on these examples. We prove the
lower bound by controlling conditional second moments under
adaptive interleaving.
\end{abstract}
\maketitle

\section{Introduction}

A learner that knows how to search over short lists of possible
histories can try each next test and compare the resulting subtrees.
In an ordinary decision tree, even a useless earlier test has to be
paid for each time it is made. In a search table we have another
option. We can forget that test as soon as it has no further effect
on the function we must compute.

We use the model of Blanc, Lange, Qiao and Tan~\cite[Section~4]{problem}.
The input consists of a dimension $n$, an upper bound $s\ge1$ on the
number of leaves of some ordinary tree for an increasing Boolean
function $f$, and a rational $0<\eps<1$. The learner may ask for
$f(x)$ at any chosen $x\in\bits^n$, using earlier answers to choose
later queries. It must write an ordinary tree of uniform error at
most $\eps$, with probability at least $2/3$, in time polynomial in
$n,s,1/\eps$. The output may be larger and may compute a function
that is not increasing. The algorithms here meet these requirements
under additional hypotheses. They leave the unrestricted question
open.

A restriction $\rho$ is a partial assignment to coordinates.
Throughout, $f_\rho$ denotes a function on the \emph{full} cube,
obtained by overwriting the assigned bits before evaluating $f$.
Write $\dist$ for disagreement probability on this cube. The path
to a node $v$ of a comparison tree gives a restriction $\pi_v$.
A representative $\rho_v$ need not use the same coordinates or even
be consistent with $\pi_v$. Its quality is measured by
$\dist(f_{\pi_v},f_{\rho_v})$.

\subsection{Learners}
Take an exact tree for $f$ with no repeated test on a path. On the
uniform random input $X$, let $Q_T(X)$ be its set of queries. Define
\[
 q_f(S)=\min_{T:\,T=f}\Pr[S\subseteq Q_T(X)],
 \qquad \calQ_\tau=\{S:q_f(S)\ge\tau\}.
\]
The minimum ranges over all exact trees, without a size bound.
We may suppress repeated tests. For a fixed $S$ there is a tree
attaining this minimum that reads all coordinates outside $S$ first.
The difficulty is to learn when the minimizing trees for different
sets need not agree.

\begin{theorem}[Approximate representatives]\label{th:approx}
Let $f$ have an exact tree of size at most $s$, and put
$L=\min(n,\cl{\log_2(4s/\eps)})$. Let $k\ge1$ be an integer and
$0<\tau\le1$. Suppose an exact tree with fresh tests and at most $s$ leaves,
truncated at depth $L$, has the following property. At each internal
node $v$ we can choose $\rho_v$ on the union of at most $k$ members
of $\calQ_\tau$, with the empty restriction at the root, such that
\[
 \sum_{v\ {\rm internal}}2^{-\operatorname{depth}(v)}
       \dist(f_{\pi_v},f_{\rho_v})\le\eps/4.
\]
Given $k,\tau$, one can learn a tree of at most $s$ leaves and error
at most $\eps$ with probability at least $5/6$ in time
\[
        (2s/\tau)^{O(k)}\poly(n,s,1/\eps).
\]
On any input satisfying the size promise, a returned tree meets the
size and error bounds. The learner can report failure. These claims
also hold for arbitrary Boolean targets. There is a deterministic
version using the more restrictive Fourier condition in
Section~\ref{sec:weights}.
\end{theorem}

The bounds include bit operations, apart from an additive polynomial
for reading the numerical parameters. One can use dyadic tolerances
by rounding down and adjusting constants. If $n=0$, a single query
suffices. A tree is always binary, with a single coordinate at each
internal node. Every copy of every leaf counts toward size.

For the exact version write the unique multilinear polynomial of $f$
as $\sum_A c_A x^A$, with $x^A=\prod_{i\in A}x_i$. Its
\emph{shadow} $\calD$ consists of all subsets of all $A$ with
$c_A\ne0$. Include the empty set for the zero polynomial. Set
$M=|\calD|$.

\begin{theorem}[Exact representatives]\label{th:exact}
For increasing $f$ a deterministic algorithm recovers the polynomial
and $\calD$ with $O(M^2\log(n+2))$ membership queries and
$\poly(n,M)$ time. It needs no bound on the degree or on $M$.
Consider exact trees in which each internal residual $f_{\pi_v}$
equals some $f_{\rho_v}$, where the domain of $\rho_v$ is a union
of at most $k$ members of $\calD$. Given $s$ and $k\ge1$, one can
write a smallest such tree if one has at most $s$ leaves, and detect
failure otherwise, in
\[
                   (2M)^{O(k)}\poly(n,s)
\]
total time. For degree $d$, $M\le s2^d$. For nonzero $f$, if the
two polynomials of $f(x)$ and $f(1-x)$ have respectively $t$ and
$u$ terms, then $M\le tu$.
\end{theorem}

In particular the exact algorithm runs in polynomial time at
logarithmic degree with fixed $k$, under the representation
condition. It is the remaining functions that must have these
descriptions. Requiring every actual path to be covered makes a
substantial difference.

\subsection{A separation}
Call $i,j$ adjacent if some fixing outside them gives AND or OR
on the two bits. Write $G_f$ for this graph and $\alpha_f(U)$ for
the largest number of pairwise nonadjacent vertices in $U$. Here
$f$ is increasing. The graph is taken before any questions have
been asked. A set with $q_f(S)>0$ is a clique of $G_f$.

\begin{theorem}[Paths versus representatives]\label{th:separate}
Put $\eta=1/(14\log_2 6)$. There is a sequence of increasing
functions $F_t$ on $10^t$ bits with comparison sizes $s=2^{6^t}$.
Theorem~\ref{th:exact} learns them exactly in $\poly(n,s)$ time
with $k=1$. For each fixed $0<\eps<1/2$ and all sufficiently large
$t$, every tree $h$ of uniform error at most $\eps$ satisfies
\[
       \Pr\!\left[\alpha_{F_t}(Q_h(X))\ge
                        c_\eps(\log_2 s)^\eta\right]\ge(1-2\eps)/2
\]
for some $c_\eps>0$. In particular this many cliques are necessary
to cover the queries on those paths. A variant forces a
superpolynomial number of sets in a search listing all sets up to
global depth and independence bounds sufficient to permit the
accurate tree. The variant still admits polynomial-time exact
learning with $k=1$.
\end{theorem}

The proof treats an arbitrary order of probes, including repeated
switches between unfinished subtrees. It places no bound on training
time or on the number of leaves of $h$. It gives a limitation of a
particular representation of search states. It gives no
computational lower bound for the unrestricted learner.

\subsection{Prior work}
Blanc et al.~\cite{blqt} use dynamic programming on restrictions in
their almost-polynomial-time proper learner. Kushilevitz and
Mansour~\cite{km} gave polynomial-time learning via the Fourier
spectrum, including exact identification for logarithmic depth.
O'Donnell and Servedio~\cite{os} give a polynomial-time Fourier
learner for monotone targets using random examples. Computing a
predictor and writing out a small tree for it are separate tasks.

Wang~\cite[Lemma~I.1]{wang} shows how to assemble an ordinary
tree from a table of predictors for the remaining functions. In
particular, his proof already tries both constant replacements
for a repeated test. We use that step. Our recurrence charges
disagreements on individual transitions and permits a total
weighted error across the table entries used by a comparison tree.
The main question here is which tables can be constructed cheaply.
Wang's Theorem~V.2 obstructs approximation of certain remaining
functions by restrictions on a few global minimal certificates.
That theorem allows the coordinates and their values to be replaced.
Our lower bound concerns the actual queries on a path and applies
to all interaction cliques. Our upper bound exploits replacement.

The probability of inspecting a particular bit is central to the
revealment method of Schramm and Steif~\cite{ss}. Here each set gets
its own minimizing tree, and we use the joint probabilities as
indices in a learning algorithm. The lower bound uses the idea of
tracking conditional values in interleaved local experiments, as
in Drucker's direct product bounds~\cite{drucker}. A second-moment
calculation for an outer function and a constraint linking pairs
of its input blocks will both be needed.

Schapire and Sellie~\cite{sellie} learn sparse polynomial
representations using membership and equivalence queries.
Erginbas et al.~\cite[Assumptions~1 and~2]{erginbas} study adaptive
sparse M\"obius transforms under noncancellation conditions.
Our reconstruction allows cancellation and uses just membership
queries to an increasing Boolean target. Its parameter counts
subsets of monomials and can greatly exceed the number of terms.
For the comparison between two orientations we apply the
cone-closed basis construction of Forbes, Ghosh and Saxena~\cite{fgs}
in its multilinear case.

\section{Finding the sets}\label{sec:weights}

A Boolean function on $m$ variables is \emph{evasive} if its
minimum worst-case tree depth is $m$. This includes $m=0$.

\begin{lemma}\label{le:joint}
For a table $g$ on a set $S$ of bits, let $j(g,S)$ be the smallest
fraction of inputs on which an exact tree for $g$ reads all of $S$.
For a uniform fixing $Z$ of the bits outside $S$,
\[
 q_f(S)=\ee_Z j(f_Z,S),\qquad
 \sum_S q_f(S)\le s,\qquad q_f(S)\le s2^{-|S|}.
\]
In particular $q_f(S)>0$ precisely when some such $f_Z$ is
evasive. The table computation takes $2^{O(|S|)}$ time.
\end{lemma}
\begin{proof}
For each fixed exterior, shortcut all queries to it in any exact tree
and retain the probes of the other bits. This gives the lower bound
by the table minimum. For equality, read the exterior first and
use a minimizing tree for each of its values. On the empty set the
minimum is one. On a nonempty constant table it is zero. Otherwise
minimize over first coordinates the average of the two minima on
the smaller tables. Memoization uses at most $3^{|S|}$ subcubes.
All denominators divide $2^{|S|}$. A positive minimum means that
every tree must sometimes read every bit, which is evasiveness.

For the sum use a \emph{single} exact tree $T$ with at most $s$
leaves and no repetitions on a path. Then
\[
 \sum_{S} q_f(S)
 \le \ee_X\sum_{S\subseteq Q_T(X)}1
 =\ee_X 2^{|Q_T(X)|}=|T|.
\]
Each leaf contributes one by its uniform mass. The score is
nonincreasing under adding coordinates. Summing over the subsets
of $S$ gives the individual estimate.
\end{proof}

If $i,j$ are nonadjacent in the increasing case, every section on
them depends on at most one of the two. In any set containing both
we could test them last and save at least one test. This proves
the clique assertion in the introduction.

\subsection{A random collection}
For each proposed $S$, use the same list of
$\cl{8(n+4)/\tau^2}$ independent uniform words as exteriors,
overwriting $S$ by all its possible assignments. Average the
table minima. By Hoeffding's inequality~\cite{hoeffding}, except
with probability at most
\[
        2^{n+1}\exp(-(n+4))<1/6
\]
the estimates for \emph{all} sets are within $\tau/4$ of the true
values. One can use the full cube instead when shorter.

Start at the empty set. Try every one-bit extension of every
accepted set, never trying a set twice, through size
$d_0=\min(n,\fl{\log_2(s/\tau)})$. Accept an estimate at least
$3\tau/4$. Abort if there are more than $2s/\tau$ acceptances.
On the simultaneous event, Lemma~\ref{le:joint} forbids this
overflow. Every set of score at least $\tau$ is found, since all
its subsets qualify as well. Close the accepted family under
subsets, which costs a further factor at most $2^{d_0}$.
The truncation and abort ensure a polynomial clock even on a bad
sample.

\subsection{A deterministic collection}
Put $\phi=2f-1$. For $A\subseteq[n]$ use the character
$\chi_A(x)=(-1)^{\sum_{i\in A}x_i}$. Define
\[
       W_f(S)=\sum_{A\supseteq S}\widehat\phi(A)^2.
\]
This is the mean over exteriors of the squared coefficient of
$\chi_S$ on the $S$-table. Indeed averaging $\phi\chi_S$ on the
inside leaves just the exterior polynomial
\[
       h_S(z)=\sum_{A\supseteq S}\widehat\phi(A)\chi_{A\setminus S}(z).
\]
Orthogonality gives the formula. In a tree for a fixed table,
leaves omitting any bit in $S$ give zero in the signed average.
Hence $|h_S(z)|\le j(f_z,S)$ and $W_f(S)\le q_f(S)$.
The inequality can lose all the signal. For example, the function
on four bits testing $2x_4+x_1+x_2+x_3\ge3$ has zero full coefficient
but is evasive. Testing $x_4$ first leaves AND or OR of three bits.
Testing a light bit first and setting it to zero leaves
$x_4$ times the disjunction of the other two light bits, of degree
three. The full coefficient vanishes by expanding
$x_4(x_1\lor x_2\lor x_3)+(1-x_4)x_1x_2x_3$.

We recall the sample construction of Alon, Goldreich, H{\aa}stad
and Peralta~\cite[Construction~3]{aghp}. A multiset of words has
bias at most $\delta$ if the average of each nonconstant character
has absolute value at most $\delta$. Choose a field of size
$Q=2^r>n/\delta$ within a factor of two of this threshold and a
nonzero binary linear functional $\ell$. For each ordered pair
$(a,b)$ of field elements use the word with coordinates
$\ell(ba^j)$, $0\le j<n$. For each nonempty parity, average in
$b$ first. The result is zero unless $a$ is a root of a fixed
nonzero polynomial of degree at most $n-1$. This proves the bias
bound. One can construct the field by enumerating monic degree-$r$
polynomials and testing for factors through degree $\fl{r/2}$,
in time polynomial in $Q$.

The estimation error for a function of Fourier $\ell_1$ norm $B$
on this multiset is at most $B\delta$. A subcube indicator has
norm one by expansion of its fixed literals. Thus $\phi$ has norm
at most $s$, as does $h_S$. Products have norm at most the product
of norms by multiplying their expansions. A multiset of bias at
most $\tau/(4s^2)$ therefore estimates $W_f(S)$ to $\tau/4$ by
averaging $h_S^2$, computed on all inside corners. This works
simultaneously for every $S$. The same search and thresholds
now find every set with $W_f(S)\ge\tau$. The deterministic version
of Theorem~\ref{th:approx} uses this family in place of $\calQ_\tau$.

\begin{lemma}\label{le:degree}
For degree $d$ and every $S\in\calD$,
\[
            q_f(S)\ge 2^{-d},\qquad W_f(S)\ge4^{-d}.
\]
Consequently $M\le s2^d$ and $M\le 8^d$.
\end{lemma}
\begin{proof}
The empty set has both scores one. Inclusion-maximal nonempty
monomials are the same in the positive and character bases, by
the invertible affine change in each coordinate. In the positive
basis the coefficients are integers by inclusion-exclusion.
Each maximal nonempty monomial therefore gives a sign Fourier
coefficient of magnitude at least $2^{-d}$. Use any one containing
$S$ for the second bound. Parseval permits at most $4^d$ maximal
monomials, each with at most $2^d$ subsets. Constants are immediate.

For the first bound the top coefficient on $S$ as a function of
the exterior is a nonzero polynomial of degree at most $d-|S|$.
Any nonzero multilinear polynomial of degree $r$ is nonzero on at
least a $2^{-r}$ fraction of the cube. Fixing everything outside a
degree-$r$ monomial preserves that coefficient and hence leaves
some nonzero value. On every exterior with nonzero top coefficient
the inside function has full degree. Depth bounds degree by the
leaf expansion, so the table is evasive and $j\ge 2^{-|S|}$.
Conclude by Lemma~\ref{le:joint}.
\end{proof}

\section{Using a table of restrictions}\label{sec:assembly}

We give an adaptation of Wang's assembly lemma~\cite[Lemma~I.1]{wang}.
It includes the effect of a test being made again after a change
of representative. All distances in the optimization are measured
on the full uniform cube.

Let $\calG$ be a table of functions containing $f$ and the two
constants. Other entries are restrictions $f_\rho$. A plan starts
at entry $f$. At an internal occurrence with entry $g$ it selects
a bit $i$ and assigns an arbitrary entry $h_b$ to each child,
$b=0,1$. Write $g_{i=b}$ for setting bit $i$ in $g$, so this has
no effect if $g$ already ignores $i$. Charge $\dist(g_{i=b},h_b)$
on that edge. A leaf with entry $g$ and output $a$ has charge
$\dist(g,a)$. The objective is the sum of charges, each multiplied
by $2^{-j}$ at depth $j$, using the child depth for edges.
These weights are part of the optimization even for plans that
repeat tests.

\begin{lemma}\label{le:assemble}
Suppose a comparison tree with fresh probes, depth at most $L$
and size at most $s$ has error $e$. For its internal nodes take
$g_v\in\calG$, with $g_{\rm root}=f$, and put
\[
         E=\sum_v2^{-\operatorname{depth}(v)}\dist(f_{\pi_v},g_v).
\]
Using membership queries and $\calG$, one can write a tree within
the same bounds $L,s$ of error at most
\[
                          e+2E+(4L+2)\gamma
\]
in time polynomial in $n,L,s,|\calG|,1/\gamma$, for $0<\gamma<1$.
No correspondence with the comparison tree is supplied.
\end{lemma}
\begin{proof}
Use a common multiset of bias at most $\gamma/s^2$. Every distance
needed between two restrictions of $f$, or between a restriction
and a tree of at most $s$ leaves, is estimated to $\gamma$. Indeed
the disagreement set is a disjoint union of at most $s^2$ subcubes
by pairing leaf occurrences. This includes constants and all
subtrees constructed using the multiset.

Use empirical distances $\widehat d$ to minimize the objective.
For entry $g$, remaining depth $j$ and leaf budget $a$, a leaf
option of cost $\min_b\widehat d(g,b)$ is always available. For
$j\ge1$, $a\ge2$, also minimize over $i,a_0,a_1$ with
$a_0,a_1\ge1$ and $a_0+a_1\le a$ the quantities
\[
 \frac12\sum_{b=0}^1
       \min_{h\in\calG}\{\widehat d(g_{i=b},h)+C_{j-1,a_b}(h)\}.
\]
Store the minimum $C_{j,a}(g)$ and attaining choices. The table
has at most $(L+1)s|\calG|$ entries and each option is evaluated
in polynomial time. One may cap budgets by $2^j$ and allocate the
full capped budget, since the costs are nonincreasing in the
budget. The multiset size times $2^j$ is a common denominator.

For comparison, take the tests of the given tree and its $g_v$,
and use at each leaf the constant entry equal to its label. At an
edge to a child $w$ the triangle inequality gives
\[
 \dist((g_v)_{i=b},g_w)\le
 \dist((g_v)_{i=b},f_{\pi_w})+\dist(f_{\pi_w},g_w).
\]
Averaging the first term over the two answers gives exactly the
parent's discrepancy, since $i$ is free on that path. The second
term charges the child's discrepancy. The total arrival cost at
the leaves is the comparison error, by freshness. The true cost
is at most $e+2E$. In the case of just a root leaf, use entry $f$
there and charge $e$. The empirical minimum is therefore at most
$e+2E+(L+1)\gamma$, since the total edge weight per level is at
most one and the leaf weights sum to one.

Now build a tree separately for every occurrence in the selected
plan. Build both children recursively. At a test $i$ and for each
branch $b$, replace every query of $i$ in that child by one common
constant $c$, shortcutting those tests. Try both values of $c$
and keep the one of smaller empirical loss against $g_{i=b}$.
The constant can differ from $b$. The average true loss of the two
choices is the full-cube loss of the unmodified child against
$g_{i=b}$, which ignores bit $i$. Empirical selection thus loses
at most $2\gamma$ beyond the latter. By the triangle inequality
the latter loss is at most the child's error against its entry
plus the actual edge charge. Replacing the charge by its estimate
costs another $\gamma$. In the final tree the child ignores $i$,
so the actual parent error averages the two branch losses.

Induction on remaining depth $j$ bounds the true error against the
entry by its selected empirical plan cost plus $(3j+1)\gamma$.
At a terminal only one $\gamma$ is needed. This proves the bound.
The plan contains at most $s$ leaves on expansion, since the child
budgets sum to at most the parent's. Shortcutting never increases
this number, including on paths of very small probability.
\end{proof}

\begin{example}
For the majority of $x,y,z$ consider a plan that reads $z$ and
then $x$. At $z=1,x=0$ the correct remaining function is $y$.
Suppose the entry selected there is $f_{z=0}=x\land y$, computed
exactly. Use exact entries elsewhere. This transition contributes
$\frac14\dist(y,x\land y)=1/16$. Following the actual answer
$x=0$ a second time would give total error $1/8$. Fixing the
child's query of $x$ to one makes this branch exact.
\end{example}

\begin{proof}[Proof of Theorem~\ref{th:approx}]
Enumerate assignments to unions of at most $k$ collected sets.
There are at most $(2s/\tau)^{O(k)}$ assignments by the
collection bound and the length cutoff $d_0$. Use the resulting
entries in Lemma~\ref{le:assemble}. One may merge rows with
identical empirical vectors for the entry and all its single-bit
restrictions, since all empirical costs and all projection
comparisons are unchanged. On the successful collection event
the required entries are present. The mass reaching depth $L<n$
in the comparison tree is at most $s2^{-L}$, because each such
prefix has a separate descendant leaf. If $L=n$ a fresh tree has
already finished. Hence $e\le\eps/4$.

Use $\gamma=\eps/(32(L+1))$. Check the resulting tree against $f$
on the same multiset and require empirical error plus $\gamma$
to be at most $\eps$. This check is sound even after selection.
On success of the collection, empirical error plus $\gamma$ is
at most $e+2E+(4L+4)\gamma\le7\eps/8$. This proves completeness,
the probability bound and the asserted time including validation.
\end{proof}

\section{Exact polynomial recovery and tree output}\label{sec:exact}

A \emph{prime} of an increasing Boolean function is an
inclusion-minimal certificate. For label $b$ it consists only of
pins to $b$, since other pins can be dropped by monotonicity.
We identify it with its set of positions.

\begin{lemma}\label{le:prime}
Every prime of an increasing Boolean function belongs to its
shadow. Two distinct variables are adjacent in its interaction
graph exactly when some prime contains both, or equivalently when
some real monomial contains both.
\end{lemma}
\begin{proof}
Leave just the coordinates of a nonempty prime free, setting all
others to the opposite bit. For a positive prime the result is
the conjunction of the free bits, and for a negative prime it is
their disjunction. Both have a nonzero full coefficient. The
restriction could only have obtained it from a monomial containing
the prime. In particular any two positions in the prime interact.
An AND section gives a positive prime through the pair by starting
at the positive corner and deleting unnecessary ones. Both specified
ones must stay, since changing either to zero already gave zero
before any deletions. Use the dual argument for OR.

Finally, a monomial containing both positions makes the mixed
difference in the two bits a nonzero multilinear polynomial.
Some Boolean exterior gives a nonzero value. Of the increasing
two-bit tables just AND and OR have this property.
\end{proof}

Monotonicity in the certificate assertion is necessary. For
$yx+(1-y)z$, setting $x=z=1$ is a prime, although no monomial
contains both.

\subsection{Consistency on a downward-closed family}

Start with $\mathcal L=\{\varnothing\}$. Maintain a downward-closed
subfamily of $\calD$. By membership queries we know $f(1_S)$ for
$S\in\mathcal L$. Subset inversion gives all true coefficients
$c_S$ at these sets, using only the same values. Put
\[
                    P(x)=\sum_{S\in\mathcal L}c_S x^S .
\]

\begin{lemma}\label{le:verify}
In $\poly(n,|\mathcal L|)$ time one can either verify that
$P=f$ everywhere or obtain $z$ with $P(z)\ne f(z)$. This
uses at most $|\mathcal L|+1$ additional membership queries.
\end{lemma}
\begin{proof}
First check whether $P$ is Boolean. Multiply out $P(P-1)$,
combining terms by $x^A x^B=x^{A\cup B}$. If the resulting
polynomial is nonzero, any inclusion-minimal nonzero coefficient
gives a witness by setting exactly its positions to one. This
input must disagree with the Boolean oracle.

For each bit $i$, form $P_{i=1}-P_{i=0}$. Check in the same way
whether this difference is Boolean. Since $P$ is already Boolean,
any failure gives a decreasing edge. Query the lower endpoint.
Either it is a disagreement, or the upper endpoint must be one
by monotonicity of $f$ and hence gives the disagreement.

We now know $P$ is increasing and Boolean. Its shadow is contained
in $\mathcal L$, so Lemma~\ref{le:prime} puts every prime there.
The lower points $1_S$ already agree by interpolation. Check all
upper points $1_{\overline S}$ with $S\in\mathcal L$. If all
checks pass, each positive input of $P$ lies above an agreeing
positive point and each negative input lies below an agreeing
negative point. This proves equality.
\end{proof}

\subsection{Extending the family}

Let $R=f-P$. For $S\subseteq[n]$ and a word $z$ supported off
$S$ denote its mixed difference by
\[
       \partial_S R(z)=
       \sum_{U\subseteq S}(-1)^{|S|-|U|}R(z\lor 1_U).
\]
This keeps the monomials containing $S$ and removes their factors
in $S$. In particular a nonzero value implies $S\in\calD$, since
$R$ consists only of missing terms of $f$.

At a disagreement begin with $S=\varnothing$. While $S\in\mathcal L$,
the value at the all-zero exterior is zero. The value at $z$ is
nonzero. Along a chain from zero to $z$ turning on one bit at a
time, binary search keeps endpoints with zero and nonzero values,
respectively. It does not require monotonicity of the mixed
difference. At adjacent endpoints $y,y\lor 1_{\{i\}}$ their
difference supplies $\partial_{S\cup\{i\}}R(y)\ne0$. Add $i$ to
$S$ and continue with $y$. As soon as $S\notin\mathcal L$, add
all its subsets to $\mathcal L$ and restart the consistency check.

Every restart adds at least one new set. At any point
$2^{|S|}\le M$. Evaluating a mixed difference costs at most
$2^{|S|}$ queries. These costs grow geometrically during a descent,
so the total per descent is $O(M\log(n+2))$. Together with
Lemma~\ref{le:verify} this proves the query bound. All coefficients
have absolute value at most $2^d$ by inversion, and every
arithmetic operation above uses polynomially many bits.
On termination $\mathcal L=\calD$, since equality of the
polynomials forces all nonzero coefficients to have been included.
This algorithm needs neither a degree bound nor an equivalence
oracle.

\subsection{Two orientations}

The following basis fact is the multilinear instance of
Forbes, Ghosh and Saxena~\cite[Lemmas~14, 15 and~17]{fgs}.
We give the short special-case argument to specify the construction
used in the counting bound.

\begin{lemma}\label{le:basis}
For a family $\mathcal A$ of subsets of $[n]$, one can choose a
downward-closed family $\mathcal B(\mathcal A)$ of the same size
such that the rows
$(\ind_{\{R\subseteq A\}})_{A\in\mathcal A}$ for
$R\in\mathcal B(\mathcal A)$ are independent. The choice is
monotone under inclusion of families.
\end{lemma}
\begin{proof}
For $n=0$ use $\mathcal A$ itself. Split at the last coordinate $i$
into the two families $\mathcal A_0,\mathcal A_1$ with $i$ absent
or present, removing $i$ from the latter. Put
$C=\mathcal A_0\cup\mathcal A_1$ and $D=\mathcal A_0\cap\mathcal A_1$.
Use the rows from $\mathcal B(C)$ and the rows from $\mathcal B(D)$
with $i$ added. This preserves the count and is monotone by
induction. The family is downward closed since
$\mathcal B(D)\subseteq\mathcal B(C)$.

Suppose a vector indexed by $\mathcal A$ has zero sum on each
selected row. Extend missing coordinates by zero. The first group
of rows forces the two entries at $U$ and $U\cup\{i\}$ to sum to
zero for every $U\in C$. Only pairs indexed by $D$ can now be
nonzero. The second group of rows forces the upper entries of all
those pairs to vanish. This proves the required nonsingularity.
\end{proof}

Let $\mathcal A$ be the nonzero support of $f(x)$, and $\mathcal U$
that of $f(1-x)$. At $T$ the latter coefficient is
$(-1)^{|T|}\sum_{A\supseteq T}c_A$. For $S\in\calD$ and $f\ne0$,
the vector $(c_A\ind_{\{S\subseteq A\}})_{A\in\mathcal A}$ is
nonzero. By Lemma~\ref{le:basis} some $R\in\mathcal B(\mathcal A)$
has a nonzero sum on it. Thus $S\cup R\in\mathcal U$ and
\[
      S=(S\cup R)\setminus(R\setminus S),
      \qquad R\setminus S\in\mathcal B(\mathcal A).
\]
There are at most $|\mathcal U||\mathcal A|$ possible differences.
This proves $M\le tu$, including cases of coefficient cancellation.
For a single nonempty conjunction equality holds.

\subsection{Representatives and the exact optimization}

List all unions of up to $k$ members of $\calD$. For each one list
all assignments and substitute them in the recovered polynomial,
dropping zero terms and combining equal monomials. These are exact
keys for equality on the entire cube. There are at most
$(2M)^{O(k)}$ choices, since every member of $\calD$ has size
at most $\log_2 M$. Include the two constants.

Process the distinct functions in order of increasing number of
relevant variables, given by the union of their nonzero monomials.
A constant costs one. For every other function $g$, consider
each relevant $i$ with both $g_{i=0},g_{i=1}$ present. Their
numbers of relevant variables are strictly smaller. Minimize
the sum of their costs, assigning infinite cost if no split works.
One can discard costs above $s$.

Induction proves this is exact for the stated class. In an
admissible comparison tree, any test of a variable irrelevant at
that node can be bypassed by either child, preserving every
remaining function below that child. Conversely, a selected split
produces the required actual cofactors. A bit that has been tested
is irrelevant to both and remains so below them. Write a fresh
copy at every use of a selected split. The output has exactly the
computed cost. Together with Lemma~\ref{le:degree} and the preceding
arguments, this proves Theorem~\ref{th:exact}.

\begin{example}\label{ex:price}
One representative set can cost more than two. Substitute four
disjoint pairs $x_{2j-1}\land x_{2j}$ for the four inputs of the
weighted threshold in Section~\ref{sec:weights}. For this example
the unrestricted minimum size is $29$, the one-set minimum is $39$,
and two sets give $29$. Here is a reproducible finite calculation.
Each of the four triples of inputs occurs as a monomial in the
outer polynomial and the full set does not. Thus the shadow of
the substituted function consists of the $4^4-3^4=175$ subsets
missing a whole pair. For $k=1$ evaluate the restrictions on these
sets on all $256$ words and remove duplicates, including the two
constants. For $k=2$ use all subsets. In the two cases there are
respectively $285$ and $419$ distinct functions. Applying the
recurrence above gives the stated costs. The all-subsets computation
also gives the unrestricted optimum.
\end{example}

\section{Forgetting completed blocks}\label{sec:forget}

Here is a useful sufficient condition for the one-set version
of Theorem~\ref{th:exact}. Suppose an exact strategy has, just
before every test of $i$, an equivalent restriction with domain
$S$ such that $S\cup\{i\}\in\calD$. We include the impending test
to allow the strategy to be used inside other strategies.

\begin{proposition}\label{prop:compose}
The condition is preserved by disjoint substitution of nonconstant
increasing functions into the slots of an increasing gate. Use
strategies satisfying the condition at both levels and finish
each requested block before going on.
\end{proposition}
\begin{proof}
Discard irrelevant gate slots. Just before a request for slot $i$
take the outer representative with domain $S$. It can be chosen
to omit $i$, since the slot is still relevant if all irrelevant
requests have been suppressed. A pin of any other slot in $S$
can be realized by an arbitrary prime of the specified sign in
that block. This substitution gives equality on the entire cube
even if the pins differ from past answers. Indeed the outer
identity holds for all values of the unpinned slots. It continues
to hold on substituting the block functions. This also permits us
to use the inner representative in slot $i$ at a partial computation
of that block.

For clarity, if a relevant outer test was preceded by a request
irrelevant in its residual, suppressing the earlier request keeps
the same residuals in the chosen child. The same observation
applies within a block. Each prime used above lies in the block's
shadow by Lemma~\ref{le:prime}. Choose a maximal outer monomial
containing $S\cup\{i\}$. For each of its positions choose a
nonzero, nonconstant inner monomial containing the required
positions in that block, including the impending raw test for
slot $i$. Use any nonconstant monomial for unused positions.
Their product has a nonzero coefficient in the composition.
Disjointness forces any contributing outer term to include every
selected slot, and maximality excludes strict supersets. Within
each block the term is specified uniquely by the product. This
proves the condition.
\end{proof}

A version with shared variables will also be useful. Take control
bits $c_1,\dots,c_m$ and a layer of fixed weight $a$. Below the
layer return zero and above it return one. At a word $z$ on the
layer return an increasing function $h_z$ of data bits, which
may overlap arbitrarily between different $z$. For a nonempty
data monomial $U$, the coefficient on all controls together with
$U$ is
\[
               (-1)^{m-a}\sum_{|z|=a} [x^U]h_z.
\]
This follows by expanding the indicator of each address. If every
needed monomial of $h_z$ extends to a nonconstant monomial in
$h_z$ for which this sum does not vanish, the strategy reading all
controls and then applying the strategy for $h_z$ satisfies the
condition, provided each payload strategy does so and at least
one such extension exists. Indeed all the controls are then in
a single shadow member. At a data test combine the address with
the payload representative. Here a needed monomial can be any
one selected to cover the local representative and next query.
Constant payloads need no data tests. One way to ensure the
nonvanishing is to use a distinct extra bit $u_z$ at each nonzero
address and return $u_z\land h_z$, testing $u_z$ first. The
monomials containing $u_z$ now occur at just one address.

\subsection{A gate on a five-cycle}

Index five control bits $x_i$ and five data bits $y_i$ by residues
modulo five. Identify a control word with its support, and put
\[
      A_i=\{i-1,i+1\},\qquad B_i=A_i\cup\{i\}.
\]
Define the gate $F$ by
\[
 F(x,y)=
 \begin{cases}
   y_i & x=A_i\ \text{or}\ x=B_i,\\
   \ind_{\{|x|\ge3\}} & \text{otherwise}.
 \end{cases}
\]
The ten special control words are distinct. Each $A_i$ lies in
$B_i$ and in no other $B_j$. These facts prove monotonicity,
since the only comparison between special words of different
weights uses the same data bit, and all nonspecial words below
weight three have value zero. Balance follows by counting. The
ten special words average one half, and eleven of the remaining
twenty-two words give each output.

There is no interaction between $x_i$ and $y_i$. For fixed
$x_{-i}=A_i$, the answer is $y_i$ regardless of $x_i$. Otherwise
$y_i$ never affects the answer. A second context,
$x_{-i}=\{i+2,i-2\}$, forces the answer to be $x_i$. Thus either
member of this pair can be selected by fixing just four control
bits outside the pair.

Let $F_0$ be the identity bit and $F_{t+1}$ the composition of
$F$ with ten disjoint copies of $F_t$.

\begin{proposition}\label{prop:gate}
For $F_t$ the degree, maximum size of a set with positive $q$,
and clique number all equal $5^t$. The minimum depth is $6^t$.
One member of the shadow per internal residual suffices for a tree
of depth $6^t$.
\end{proposition}
\begin{proof}
For $F$ the monomial on $y_i$ and the four controls other than
$x_i$ is nonzero. Its coefficient follows from the difference in
$y_i$, the indicator that $x_{-i}=A_i$. There is also a monomial
on all five controls. With all data zero, the accepted control
words have counts $5,5,1$ in weights $3,4,5$. The full coefficient
is $5-5+1=1$. No monomial uses more than five bits by the five
missing edges. In particular these coefficients show depth at
least six. If the first test is $x_i$, the indicated monomial on
$y_i$ survives both answers. If the first test is $y_i$, the
monomial on all controls survives both. Reading the controls and
then at most one data bit achieves six. This strategy also meets
the condition of Proposition~\ref{prop:compose}. When $y_i$ is
requested, discard the answer to $x_i$. During the control tests
use the monomial on all controls.

For disjoint composition the interaction graph is obtained by
substituting the corresponding graphs at essential slots. For
pairs within a block, fix the other blocks to make its slot
pivotal. For pairs across blocks, use an AND or OR witness outside
and make each inner variable pivotal. Conversely the indicated
interactions are necessary by fixing all other variables. Thus
each clique at a parent can meet at most five blocks. The product
of full-control monomials gives a monomial of degree $5^t$ by
the noncancellation argument of Proposition~\ref{prop:compose}.
Lemma~\ref{le:degree} and the clique bound give the two remaining
equalities involving $5^t$.

For the depth lower bound, an adversary in each block preserves
the option of either output until at least the block's minimum
depth has been spent. At depth $r\ge2$, for any requested test
some answer leaves depth at least $r-1$. At depth one, ignore
irrelevant requests until the single relevant bit is queried.
At that point offer the choice of block output to the outer
adversary and keep later replies consistent. Any assignment of
the still undecided outputs is possible by disjointness. The
outer adversary can force at least six such decisions, even if
the raw queries are interleaved. This gives the product lower
bound. The matching upper bound and the representation assertion
follow from the strategy above and Proposition~\ref{prop:compose}.
\end{proof}

Since $s=2^{6^t}$, the degree estimate in Lemma~\ref{le:degree}
suffices for the polynomial running time in
Theorem~\ref{th:separate}. The comparison strategy uses at most $s$ leaves.
The learner receives no names of blocks or other structural advice.
As a check on the size of this allowance, the actual minimum leaf
count for $t\ge1$ is at least $2^{6^{t-1}}$. To see this, consider
the bottom gates as disjoint blocks in a tree for $F_t$. Every
single probe leaves either output possible in a fresh bottom gate.
Predict at each node the child with more leaves and count a mistake
on going to the other child. Answer the first probe in each bottom
gate by a mistake, and at the first such touch choose its output
by the depth adversary for $F_{t-1}$. Complete the block consistently.
At least $6^{t-1}$ gates must be touched. Each mistake at least
halves the remaining leaf count.

The depth bound alone already distinguishes two models at small
error. A shallower tree disagrees somewhere with $F_t$. Their
difference is a nonzero multilinear polynomial of degree at most
$6^t$, so its error is at least $2^{-6^t}$ by the argument of
Lemma~\ref{le:degree}. Covering the longest path at smaller error
takes at least $(6/5)^t$ cliques. We next prove a fixed-error
statement.

\section{An adaptive lower bound}\label{sec:lower}

For a deterministic query strategy let its transcript include the
answers, the chosen variables and the stopping point. Under the
uniform distribution each fixed transcript gives a subcube.
Consequently the hidden inputs to disjoint blocks are still
independent conditional on the transcript, with each local law
given by the local pins. We use only fresh tests. Repetitions can
be removed without affecting the function or the set of distinct
queries.

\subsection{Second moments under separate constraints}

Consider independent input blocks, each giving a hidden balanced
sign $Z_j$. A local rule specifies the allowed continuations of
the local queries in each block. It permits stopping and is
independent of the histories in other blocks. At local transcript
$x$ in block $j$, put
\[
 m_j(x)=\ee[Z_j\mid x],\qquad
 v_j(x)=\max_{\text{legal continuations}}
      \ee\!\left[m_j(\text{final local transcript})^2\mid x\right].
\]
The maximum exists by finiteness, and $m_j^2\le v_j\le1$ since
one may stop. Write $u_j$ for the initial $v_j$. At any local
query the two possible next $m_j$'s average to $m_j$, and the two
next $v_j$'s average to at most $v_j$, by following the query by
optimal continuations.

\begin{lemma}\label{le:moment}
For a real-valued function $H$ of the signs, consider the maximum of
$\ee[\ee[H(Z)\mid\text{transcript}]^2]$ over all strategies
obeying the separate constraints. It equals
\[
              \sum_A\widehat H(A)^2\prod_{j\in A}u_j .
\]
This permits switching between partially observed blocks.
\end{lemma}
\begin{proof}
Use the multilinear expansion of $H$ in sign coordinates. At
each transcript expand $H^2$ formally, replacing a first power of
$Z_j$ by $m_j$ and a second power by $v_j$. Denote the resulting
value by $V$. It is affine in the pair $(m_j,v_j)$ with all other
moments held fixed.

The coefficient of $v_j$ is nonnegative. Writing
$H=H_0+Z_j H_1$, this coefficient is obtained by applying the same
substitution to $H_1^2$ over the remaining variables. It is the
expectation of a square under independent real variables with
these first and second moments. Such variables exist, for example
by adding independent fair signs times $\sqrt{v_i-m_i^2}$ to
the means. When a global step selects block $j$, only that pair
of moments changes. Its conditional update inequalities show that
$V$ cannot increase in expectation. This reasoning holds at each
transcript of an adaptive strategy.

On stopping, reducing each $v_j$ to $m_j^2$ can only decrease $V$,
and gives $H(m)^2$. By conditional independence, this is the
square of the posterior mean. Initially each $m_j=0$, so only
equal monomials in the square contribute, giving the displayed
upper bound. Conversely run the optimal local continuations
independently. The resulting posterior means are independent,
centered, and have second moments $u_j$. Taking the expectation
of $H(m)^2$ gives equality.
\end{proof}

\subsection{The ten-bit calculation}

For the sign function of the outer gate define
$P(z)=\sum_A\widehat H(A)^2 z^{|A|}$, where the sign coordinates
have value $2b-1$ at bit $b$. Then
\begin{equation}\label{eq:noise}
      P(z)=\frac{65z+30z^2+20z^3+10z^4+3z^5}{128}.
\end{equation}
Here are details of the calculation. Average out the data bits,
getting a function $h$ of the controls with values $0$ at the ten
special words and $2\ind_{\{|x|\ge3\}}-1$ elsewhere. The other
terms of $H$ are the five data signs times the indicators of
$x_{-i}=A_i$. The latter indicators have sixteen coefficients
of magnitude $1/16$ each, on subsets of the four specified
controls. For $h$ the squared coefficients summed by degree have
numerators
\[
                   0,\ 125,\ 40,\ 10,\ 0,\ 1
                   \qquad\text{over }256.
\]
For a direct verification use
\[
 \widehat h(U)=2^{-5}\!\!\sum_{x\notin\{A_i,B_i:\,0\le i<5\}}
 (2\ind_{\{|x|\ge3\}}-1)(-1)^{|U\setminus x|}.
\]
At degrees one, two, three, four and five the absolute values
times sixteen are respectively $5,2,1,0,1$ for every set of that
size. Adding $5z(1+z)^4/256$ for the data terms proves
\eqref{eq:noise}.

Let $u_t(b)$ be the largest expected square of the posterior mean
of $2F_t-1$ under the requirement
\[
                    \alpha_{F_t}(Q)<b
\]
on every path. Here $b$ is a positive integer and $Q$ the set
probed so far. This strict bound is hereditary on prefixes.
Each child separately has the same bound. All block outputs are
independent balanced bits by induction. Dropping any constraints
between children, Lemma~\ref{le:moment} gives
\begin{equation}\label{eq:ordinary}
                    u_{t+1}(b)\le P(u_t(b)).
\end{equation}
The essential step is to increase $b$ without losing all control
of this quantity.

\begin{lemma}\label{le:cross}
For $b\ge1$,
\[
     u_t(b)\le1/100\quad\Longrightarrow\quad
     u_{t+1}(2b)\le39/40.
\]
\end{lemma}
\begin{proof}
Put $\delta=1/100$. Consider any legal strategy for the latter
budget. Stop just \emph{before} the first query that would bring
the independence number of one child to $b$. This decision uses
the next query index, which is known without its answer. If no
such query occurs, stop at the terminal transcript.

Use local $m_j,v_j$ for the constraint strictly below $b$, up to
this stop. Since each local process is frozen during queries to
other blocks, conditional averaging gives
\[
                    \ee[m_j^2]\le\ee[v_j]\le\delta
                   \qquad\text{for every child }j .
\]
One can extend every stopped path by idle steps to a common
finite horizon to see the averaging directly.

If a child is about to reach $b$, let $k$ be the \emph{other}
child in its pair $x_i,y_i$. Otherwise choose a fixed child.
There are no edges at all across the pair, so the independence
numbers of the two queried sets add as a lower bound on the
parent's. Thus on every continuation, block $k$ remains strictly
below $b$. This includes the case in which the stop was terminal.

Given the stopped transcript, let $W$ be the four other control
blocks in the forcing context for $k$. Their required values force
the parent to equal block $k$. The conditional probability of this
event is at least
\[
       2^{-4}\prod_{j\in W}(1-|m_j|)
               \ \ge\ 2^{-4}\Big(1-\sum_{j\in W}|m_j|\Big).
\]
In analyzing the remaining variance, reveal the entire exterior
of block $k$ in addition to the final transcript. This can only
decrease expected conditional variance. For each fixed compatible
exterior, the continuation is a legal strategy on $k$ with its
present pins and the strict bound $b$. On a forcing exterior, the
expected final conditional variance of the parent sign, after this
extra information is granted, is therefore at least $1-v_k$.

It follows that the expected final variance conditional on the
stopped transcript, without giving the extra information, is at
least
\[
                 \frac{1-\sum_{j\in W}|m_j|-v_k}{16}.
\]
Indeed multiply the product lower bound by $1-v_k$ and use that
all the factors lie in $[0,1]$. The index $k$ and set $W$ are
adaptive, so use the five control blocks and all ten children
respectively to obtain
\[
 \ee\sum_{j\in W}|m_j|
 \le \sqrt{4\sum_{j\ {\rm control}}\ee[m_j^2]}
 \le\sqrt{20\delta}\le1/2,\qquad
 \ee[v_k]\le10\delta .
\]
The expected variance is at least $(1-1/2-1/10)/16=1/40$.
Since the parent is a sign, the expected square of its conditional
mean is at most $39/40$.
\end{proof}

\subsection{Iteration}

Thirteen further steps of~\eqref{eq:ordinary} bring $39/40$ below
$1/100$. For a check with integers start at $a_0=975000$ and put
$a_{j+1}=\cl{10^6 P(a_j/10^6)}$. The successive upper numerators are
\[
\begin{gathered}
953993,\ 916646,\ 853084,\ 752746,\ 612450,\ 447829,\ 292015,\\
172784,\ 95619,\ 50843,\ 26446,\ 13597,\ 6949.
\end{gathered}
\]
All coefficients of $P$ are nonnegative. Since $u_0(1)=0$,
Lemma~\ref{le:cross} and induction give
\[
                      u_{14r}(2^r)\le1/100 .
\]
On $[0,1/100]$, $P(z)\le(13/25)z$ by~\eqref{eq:noise}.

For the fixed $\eps$ choose an integer $c\ge0$ such that
$(13/25)^{c/2}/10\le (1-2\eps)/2$. For $t\ge c$ set
$r=\fl{(t-c)/14}$. Then $\sqrt{u_t(2^r)}\le(1-2\eps)/2$.
Truncate any proposed tree just before its queried independence
number would reach $2^r$. In the correlation calculation assign
the numerical prediction zero on truncated paths and use the
original sign elsewhere. This bounded predictor has correlation
at most $\sqrt{u_t(2^r)}$ by conditioning on its transcript and
applying Cauchy--Schwarz. Its correlation differs from the original
one by at most the probability of truncation. Any tree of error
at most $\eps$ has original correlation at least $1-2\eps$.
Hence the probability of reaching independence number $2^r$ is
at least $(1-2\eps)/2$. Since
\[
      2^r\ge2^{-1-c/14}(6^t)^{1/(14\log_2 6)},
\]
this proves the probability assertion in Theorem~\ref{th:separate}.
The zero prediction was used only in the inequality.

\section{The cost of listing histories}\label{sec:history}

A natural alternative to the polynomial shadow is to limit the
number of pairwise nonadjacent tests on a path. For $a\ge1$ write
\[
 \mathcal A(a,d)=\{U\subseteq[n]:|U|\le d,\ \alpha_f(U)\le a\}.
\]
This permits many different patterns of interactions. In particular
it includes every set of size at most $d$ covered by $a$ cliques.

\begin{proposition}\label{pr:list}
Put $m=|\mathcal A(a,n)|$. Given membership queries to an increasing
$f$, one can optimize exact trees with a bound of $s$ leaves in
$\poly(n,m,s)$ time in either of two models.
\begin{enumerate}
\item Every queried set on a path is in $\mathcal A(a,n)$.
\item Every internal residual has an equivalent full-cube
restriction with domain in $\mathcal A(a,n)$.
\end{enumerate}
In each model the algorithm writes a minimum-size admissible
tree or reports that none meets the bound.
\end{proposition}
\begin{proof}
By Lemma~\ref{le:prime}, $M\le m$, so the polynomial can be
recovered and the graph read from its terms. Enumerate the
family by one-bit extensions, stopping whenever the
independence bound is exceeded. From any admitted set, the
cost of checking a proposed extension by trying all its subsets
is polynomial in $n,m$, since all subsets of the parent were
admissible. The sum of the numbers of assignments to admitted
sets is at most $m^2$ by the same downward closure.

In the first case use each set and assignment as a state.
Test constancy by the two corners of the remaining cube. Otherwise
minimize the sum of the two costs over fresh probes whose addition
preserves admissibility. On expansion the depth is at most
$\fl{\log_2 m}$, so at most $m$ ordinary leaves occur. In the
second case use exact polynomial keys as in Section~\ref{sec:exact}.
The size bound is now important on expansion, because the set in
a key can omit earlier tests.
\end{proof}

\subsection{An address on pairs}

We complete the proof of Theorem~\ref{th:separate}. Fix $\eps$ and
take $t\ge1$, $D=6^t$. Use $D$ new control bits, and
$N=\fl{\sqrt{\binom{D}{D/2}}}$ new data bits. Assign each
unordered pair of distinct data bits its own control word of
weight $D/2$. On these words return the conjunction of that
pair, on the unused middle words return zero, and elsewhere
return zero below the layer and one above it. Call this increasing
function $J$. The data bits form a clique. The real coefficient
on all controls and any particular data pair is
$(-1)^{D/2}$ by the address calculation in Section~\ref{sec:forget}.
Thus the strategy testing controls and then the indicated pair
satisfies Proposition~\ref{prop:compose}'s condition.

Choose an integer $h$ with $p=(1-2^{-h})^2>2\eps$. On two
fresh disjoint sets of $h$ bits let $A$ be OR and $B$ be AND.
On disjoint copies of $G=F_t$ and $J$ define
\[
                      K=AB\ \lor\ AG\ \lor\ BJ .
\]
This function is increasing. Test the switches and then at most
one of the two blocks. This gives depth at most $2h+D+2$ and a
comparison size bound $s'=2^{2h+D+2}$. The dimension $n'$ is
$2h+10^t+D+N=O_\eps(2^D)$. The multilinear identity
\[
                 K=AB+A(1-B)G+(1-A)BJ
\]
shows that each nonempty monomial of either block extends to
one containing every switch variable. Indeed its coefficient
times the corresponding full-switch coefficient is nonzero and
no other summand involves that block. Thus one shadow member
suffices for every internal residual of this strategy, including
during the initial switch tests. The degree is at most $2h+D+2$.
Theorem~\ref{th:exact} learns $K$ in $\poly(n',s')$ time.

On the event $A=1,B=0$ of probability $p$, the target is $G$.
For a tree of error at most $\eps$ fix the switches to such a
setting and all the $J$ variables so that the restricted error
is at most $\eps/p<1/2$. This is possible by averaging. The graph
induced on $G$ by $K$ is exactly the graph of $G$, since every
exterior makes the function of $G$ either constant or $G$ itself.
The restricted tree must have a path with independence number at
least $k_t=\fl{c_{\eps/p}D^\eta}$ for all sufficiently large $t$.
That path lifts to a path in the original tree. Any global bounds
$a,d$ permitting all its actual queries therefore satisfy
$a,d\ge k_t$.

Even just the $k_t$-subsets of the data bits of $J$ now give
\[
               |\mathcal A(a,d)|\ge\binom{N}{k_t}
               \ge (N/k_t)^{k_t}.
\]
Since $\binom{D}{D/2}\ge 2^D/(D+1)$, the logarithm of this
quantity is $\Omega_\eps(D^{1+\eta})$. This is superpolynomial
in the sense that the number of sets exceeds every polynomial in
$n',s',1/\eps$ as $t$ grows. The same argument works for global
bounds on the number of cliques in a cover, as the data subsets
themselves are cliques. This proves the remaining assertion of
Theorem~\ref{th:separate}. It concerns listing \emph{all} the
permitted sets. Procedures using a smaller collection or solving
different subproblems after identifying the switches are not
subject to this counting argument.

\subsection{Checks on one gate}

For the ten-bit gate, the $x$'s form a clique, the $y$'s form
an independent set, and $y_i$ has neighbors exactly $x_j$ with
$j\ne i$. Indeed, for fixed $x$ at most one data bit is live,
and the other claims follow from the monomials in
Proposition~\ref{prop:gate}. Hence the graph has $2^5+5\cdot2^4=112$
cliques including the empty set. All are in the shadow and have
positive $q$.

The following small calculation compares the two models of
Proposition~\ref{pr:list}. With literal histories, in addition to
minimum exact size one can calculate minimum error and maximum
expected squared posterior mean separately. At each permitted
assignment let $p$ be the fraction of its completions with value
one. The stopping options for these two quantities are
$\min(p,1-p)$ and $(2p-1)^2$. Compare each with the corresponding
averages of the two child optima over all permitted tests. Use
the minimum for error and maximum for the second moment. The
table reports the root results.
\[
\begin{array}{c|r|r|c|c|c}
 a & \text{sets}&\text{assignments}&\text{minimum error}&
  \text{second moment}&\text{exact leaves}\\ \hline
 1 &112 &1053 &1/32 &15/16 &\text{infeasible}\\
 2 &512 &12393&0 &1 &22
\end{array}
\]
For one-clique representatives there are $213$ distinct
polynomial keys and the minimum exact size is $22$. A separate
optimization with all restrictions gives the same minimum.
These finite values illustrate the difference between erasing
a past test and forbidding the test in the first place.

\section{Parameter choices and scope}

The parameters can be tried without advice. For example, at
integer cost $r\ge1$ allow $2^r$ sets during exact polynomial
recovery. Abort as soon as the current family exceeds this bound.
Before adding a set $S$, the preceding set of size $|S|-1$ in
the descent and all its subsets were already present. Thus
listing the new subsets costs at most twice the old family size
in set operations. The same cap controls all preceding mixed
differences. For a nonconstant function the first successful cost
is $h=\cl{\log_2 M}$. Retain the polynomial and at multiples of
$h$ try $k=r/h$ in the exact optimization.

For the deterministic approximate search, at cost $r$ try each
pair of integers $k\ge1$, $j\ge0$ with
\[
               k(1+\cl{\log_2 s}+j)=r,\qquad \tau=2^{-j}.
\]
Output only a validated success. By Theorems~\ref{th:approx}
and~\ref{th:exact} the total time through cost $r$ is
$2^{O(r)}\poly(n,s,1/\eps)$. Use a single query for $n=0$, and
two opposite corners suffice to recognize a constant increasing
target. These trials can be interleaved with other sound learners.
When using random collection with a specified ceiling on the
cost, the guarantee needs only the collection event at one
sufficient pair. The deterministic validation of earlier successes
is independent of that event.

The search table can represent an earlier decision by a different
set of pins. The proof of the path lower bound deliberately counts
every actual query, regardless of when its answer ceases to matter.
To rule out replacing those histories by other restrictions one
would have to control their remaining functions as well.

For an unrestricted target, Theorem~\ref{th:approx} would suffice
if one could always find a comparison with small weighted
discrepancy and $(2s/\tau)^{O(k)}$ polynomial in the input
parameters. No such assertion is proved here. Even a failure of
the one-set optimum in Example~\ref{ex:price} concerns a prescribed
leaf budget. It presents no obstruction to a polynomial increase
in output size.

\end{document}